\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,array,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,titlesec,microtype}
\definecolor{sea}{HTML}{075D64}
\definecolor{ink}{HTML}{162D45}
\definecolor{grey}{HTML}{475D68}
\usepackage[colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,pdfauthor={Daniel Kanaan}]{hyperref}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{sea}}{\thesubsection}{.6em}{}
\newtheorem{thm}{Theorem}

\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\HH}[1]{\par\noindent\textbf{#1}\quad}

\newcommand{\e}{\varepsilon}
\newcommand{\dochead}[1]{\thispagestyle{empty}\noindent{\color{sea}\sffamily\bfseries RESEARCH MANUSCRIPT\quad / \quad 31 DECEMBER 2026}\par\vspace{2mm}
{\color{ink}\noindent\rule{\linewidth}{1.2pt}\par\vspace{3mm}
\raggedright\sffamily\fontsize{23}{26}\selectfont\bfseries #1\par}\vspace{4mm}
{\noindent\textsf{\textbf{Daniel Kanaan}}\quad\small Independent researcher, France\quad
\href{https://orcid.org/0009-0006-5641-1345}{0009-0006-5641-1345}}\par\vspace{4mm}}
\begin{document}
\dochead{Optimal pair queries for binary recovery\\and noisy heat measurements}
\noindent\textbf{Abstract.}
A hidden binary word is read by tests involving at most two coordinates. For each local state the adversary can return any response in a prescribed nonempty set. Join two positions when one test distinguishes all four states, and write $\nu$ for the maximum matching size. We prove that every deterministic adaptive strategy needs at least $r-\nu$ tests in the worst case. If the isolated positions can be read individually, a fixed list attains equality. We give finite counterexamples when readability is dropped or the alphabet is enlarged. For any alphabet with at least two symbols, we prove that $2n$ letters can be recovered in $n$ tests exactly when the separation graph has a perfect matching. We apply the result to noisy entries of heat matrices generated by disjoint switches. The mathematical results are formalized in Lean~4.

\section{How many readings are necessary?}
A scalar reading may completely distinguish two bits. It may also distinguish three of the four states from one another yet leave one ambiguous pair. Can a strategy use the second kind of reading to beat every fixed cover by fully separating tests? For independent binary positions with individual access, we prove that the optimal fixed cover already attains the adaptive minimum.

Let $x\in\{0,1\}^r$ be arbitrary. All $2^r$ words are possible. A test $T$ specifies two indices $i,j$ and a nonempty response set $T_{ab}$ for each input pair $(a,b)$. Its actual answer may be any element of $T_{x_ix_j}$. Indices may repeat. Tests ignoring one or both inputs are allowed. The test family is fixed in advance. A deterministic strategy selects tests from this family based on past answers and must recover every word for every allowed sequence of answers. Cost is maximum depth. There is no consistency requirement between the errors of repeated readings.

The response rule is the one used in exact active learning by Hanneke \cite[Section 2]{han} and Guillory and Bilmes \cite[Section 2.2]{gb}. See also the query protocols of Balc\'azar et al.\ \cite[p.~926]{bal}. Here each hypothesis is a word, each test has unit cost and at most two coordinates determine its possible replies. Two local states are confusable if they share an output, as in Shannon's zero-error criterion \cite[p.~9]{sha}.

Join distinct $i,j$ in the \emph{separation graph} when an available test on them has four pairwise disjoint response sets. Write $\nu$ for the largest number of disjoint edges. A position is individually readable if some test determines its bit whatever the other bits may be. In particular a separating pair makes both endpoints individually readable, even when the test depends on both bits.
\begin{thm}\label{t:opt}
Every successful adaptive strategy costs at least $r-\nu$. If every isolated vertex is individually readable, a fixed list of $r-\nu$ tests suffices.
\end{thm}
\begin{proof}
Retain a subset of the words consistent with the transcript. Each coordinate in this subset is fixed, or is a copy or complement of one free bit. Every free bit occurs, and all their joint settings are present. Initially there are $r$ free bits.

When the next test sees at most one free bit, fix that bit if necessary and choose any permitted answer. If the test sees two different free bits and two local states share an answer, give that answer and keep exactly those two states on the tested pair. Some tested position distinguishes the two states. Its bit remains free and the other position is now a constant, copy or complement of it. Make this substitution throughout the retained family. The number of free bits drops by one.

Otherwise the test sees two different free bits and fully separates the four states. Freeze both bits and choose an answer. Record the tested pair. Recorded pairs form a matching because the two tested positions are now fixed permanently. At a successful leaf there is at most one consistent word. If the path used $q$ tests and recorded $k$ pairs, $r\le q+k$ and $k\le\nu$. Conversely, use one separating test per edge of a maximum matching and read the remaining $r-2\nu$ positions separately. Each unmatched position is either isolated or can be read using any incident edge. None of these choices requires an earlier answer.
\end{proof}

The fixed construction uses Gallai's edge-cover identity \cite{gal} and the matching extension of Norman and Rabin \cite[p.~319]{nr}. See also Schrijver \cite[Theorems 19.1--19.2]{sch}. For equality queries in majority search, two colour classes in a component are determined up to reversal \cite[pp.~3--4]{chu}, \cite[Section 3]{maj}. We retain this freedom when two free bits admit an ambiguous reply by selecting two compatible states. Fully separating steps then consume disjoint pairs of sites.

The retained set in the proof is a subset of the consistent words. Retaining only a subset is legitimate because every continuation must succeed on all of them.

\section{Where the formula stops}
\begin{cor}\label{c:perfect}
For $r=2n$, recovery in $n$ tests is possible precisely when the separation graph has a perfect matching. The statement holds for independent letters from any common alphabet of cardinality at least two, with separation required for all ordered pairs of letters.
\end{cor}
\begin{proof}
On every successful path all letters must be touched, since changing an untouched one leaves the path possible. Thus every test touches two fresh letters. At a reachable node all settings of the fresh letters are possible for any consistent setting of the old ones. An overlap between two local states permits a common answer. Choose the same other letters in both words. All later tests must use fresh letters and can be answered identically, a contradiction. Any successful path therefore yields the matching. Its converse is immediate.
\end{proof}

The criterion does not require single-letter access. For odd lengths or higher budgets the other assumptions matter.

\begin{prop}\label{p:cases}
The following triples are attainable. The costs in the last two columns are minima in the worst case.
\begin{center}
\begin{tabular}{lrrr}\toprule
Menu & $r-\nu$ & Adaptive & Fixed\\\midrule
Two bits, three point indicators & 2 & 3 & 3\\
Two bits, two indicators and parity & 2 & 2 & 3\\
Three ternary letters, individual access & 3 & 2 & 2\\\bottomrule
\end{tabular}
\end{center}
\end{prop}
\begin{proof}
For the first row offer the indicators of $00,01,10$. There is no separating pair. After two negative answers at least two words remain, while all three indicators determine the word.

Next replace the last indicator by parity. Ask parity first. On an even reply test for $00$, and on an odd reply test for $01$. No single binary response can suffice. A fixed list of two point indicators misses two words. Parity and a point indicator leave the opposite parity class unresolved. Repetition adds no information. All three tests together suffice.

Finally let the letters $x,y,z$ lie in $\{0,1,2\}$, with all individual readings available. One extra test reports $(x,y)$ with $10$ recoded as $00$. Another reports $(x,z)$ with $20$ recoded as $00$. Neither separates the nine inputs. Their second components give $y,z$. If both readings are ambiguous, their possible first letters intersect in $\{0\}$. Otherwise a first letter is already determined. One test cannot touch all three sites.
\end{proof}
The two binary menus are elementary instances of restricted membership search \cite{dam}. In fact, order the four words as $00,11,10,01$. Up to reversing answers, the second menu gives exactly the three nonconstant threshold cuts in that order. This is the four-object case of binary search \cite{das}, as in the adaptivity example in \cite[proof of Theorem 4]{gb}. The counts above omit the constant cut, which provides no information.

The first two menus lack individual readings for the isolated sites. The third retains them. Its two indistinguishable states need not preserve a whole free ternary letter. This is the binary step in the adversary proof.

\section{Scalar observations of a switched matrix}
Let $L$ be a real square matrix indexed by a finite labelled set $D$. Take disjoint supports $S_1,\dots,S_r\subseteq D$ and real involutions $U_i$ whose rows and columns outside $S_i$ agree with the identity. Put
\[
 V_x=\prod_{i=1}^r U_i^{x_i},\qquad L_x=V_x L V_x,\qquad K_x(t)=\exp(-tL_x).
\]
Choose any prescribed set of times. One query selects $t$ in this set and $p,q\in D$, possibly equal. The reply is any real $y$ with $|K_x(t)_{pq}-y|\le\e$, for a fixed $\e\ge0$. This includes the heat kernel when the $L_x$ are graph Laplacians. We recover the indexed word. No assumption of an isomorphism test is involved.

\begin{thm}\label{t:switch}
All $L_x$ have the same characteristic polynomial. The entry $K_x(t)_{pq}$ depends only on the letters attached to the supports containing $p$ and $q$. For $p\in S_i$, $q\in S_j$, $i\ne j$, compute the four numbers at $(p,q)$ in
\[
 K_0(t),\quad U_i K_0(t),\quad K_0(t) U_j,\quad U_i K_0(t) U_j .
\]
Join $i,j$ if one such query in either order gives four values whose six pairwise gaps are all strictly greater than $2\e$. Let $\nu$ be the maximum matching size in this graph. If every isolated site is individually readable, then a budget $m$ suffices for adaptive recovery exactly when it suffices for fixed recovery, equivalently $m\ge r-\nu$.
\end{thm}
\begin{proof}
For $i\ne j$ the product $(U_i-I)(U_j-I)$ vanishes. The switches commute and $V_x^2=I$. Similarity preserves the characteristic polynomial, and conjugation commutes with the matrix exponential. Thus $K_x(t)=V_x K_0(t)V_x$. In row $p$ and column $q$ of $V_x$ only the switches at those endpoints can occur. This proves the four-value formula. With two fixed endpoints there is no dependence, even if all times are known. With one active letter the test uses two copies of that letter, with only the diagonal states used.

Two closed intervals of radius $\e$ about scalar values intersect precisely when the distance between their centres is at most $2\e$. A common midpoint witnesses equality. The graph just defined is therefore the separation graph of Theorem~\ref{t:opt}, which proves the budget claim.
\end{proof}

\section{Earlier results and scope}
\HH{What the matching counts.}
For a fixed list, any two possible words must have disjoint response sets on at least one test. Otherwise a common answer at every step gives the same transcript. This is the separation requirement behind separating systems \cite{kat} and test cover \cite{test}. A bound on the size of a tested subset of objects differs from the locality condition here. One question about two coordinates can split an exponentially large set of words.

Damaschke \cite[Theorem 15]{dam} also uses matchings for restricted membership search. There the unknown is one object, and each allowed set contains at most two objects. Here the vertices are coordinates, and a separating edge recovers two bits. The lower bound in Theorem~\ref{t:opt} accounts also for tests that distinguish some local states but fail to separate the pair. It shows why such tests cannot improve on the fixed construction under the readability hypothesis.

\HH{Other observation models.}
In system diagnosis \cite{pmc} a faulty tester can give arbitrary reports about another unit, with a bound on the number of faults in the diagnosis problem. Eppstein, Goodrich and Hirschberg \cite{epp} count rounds of disjoint pair tests. Mazumdar and Pal \cite{maz} study local encodings and recovery under distributional assumptions. Adversarial feedback, perturbed sums and noisy decision trees occur in \cite{klo,li,jia}. Our cost counts individual tests in the worst case over the full cube and all permitted answers, including different replies to repeated tests.

\HH{Spectral data.}
Graph switching and block similarities are classical \cite{gm,hae,but,mah}. In particular, Kirkland, Plosker and Zhang \cite[proof of Theorem 4]{kpz} obtain common rows of adjacency powers and hence of quantum walk matrices for partially switched cubes. Partial observations and ambiguity under similarity also arise in network identification \cite{cout} and discrete inverse problems \cite{bla,covi}. Mitra \cite{mit} uses an entire diffusion metric at one time. Gladden \cite{gla,gla2} studies nonlinear responses at one port. In a calibrated five-vertex family, three fixed scalar readings identify a hidden block \cite{gla2}.

Our question concerns the exact cost of identifying a labelled switching word by entries of a linear heat matrix with bounded adversarial error. It uses the two-coordinate dependence of each entry. We make no priority claim for the switching identity, the fixed edge-cover construction or the use of scalar diffusion measurements.

\section{Formal verification and authorship}
The companion sources use Lean and Mathlib 4.36.0. The statements below identify the formal scope. A word is extended outside indices $1,\ldots,r$ by fixed values. Index zero is a dummy index for fixed endpoints.
\begin{center}
\small\begin{tabular}{@{}p{.31\linewidth}>{\raggedright\arraybackslash}p{.63\linewidth}@{}}\toprule
Claim & Declaration in the companion sources\\\midrule
Theorem~\ref{t:opt} & \texttt{PairBudget.matching\_lower}, \texttt{maximum\_exists}, \texttt{singletons\_iff}, \texttt{exact\_cost}\\
Corollary~\ref{c:perfect} & \texttt{PairBudget.tight\_iff}\\
Proposition~\ref{p:cases} & \texttt{PairBudget.Boundary.binary\_costs}, \texttt{ternary\_fixed}, \texttt{ternary}\\
Theorem~\ref{t:switch} & \texttt{ChainSwitch.cospectral\_heat}, \texttt{invisible}, \texttt{cross\_states}, \texttt{noisy\_family}, \texttt{heat\_cost}, \texttt{Noisy.midpoint}\\\bottomrule
\end{tabular}
\end{center}
No evaluation of a particular graph or of a decimal threshold is used by these statements. The proof checker verifies formal assertions against their definitions. Independent review of the definitions and the literature is still warranted.

\HH{Contributions and AI disclosure.}
Daniel Kanaan initiated and directed the project. He chose to pursue the spectral question, guided the investigation through successive requests for counterexamples and alternative approaches, and required a literature review and formal verification before submission. He asked for a clear account of the division of work between himself and AI.

OpenAI ChatGPT and Codex formulated the mathematical statements, developed the proofs and examples, searched and compared the literature, wrote the Lean code, ran the checks and drafted and revised the manuscript. Lean checked the formal proofs. Kanaan does not claim to have personally derived or verified the proofs. He reports no human verification or understanding of any part of the proofs. No independent human review is claimed.

\end{document}